\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Pentagonal minimum deck size and exact period for k-player War cycles},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05A05, 37B15, 91A46},
  pdfkeywords={deterministic War, pentagonal numbers, cycle period, least common multiple, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\ifdefined\subjclass
\DeclareMathSymbol{,}{\mathpunct}{letters}{"3B}
\fi

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{C10}{145}{%
  \ifstrequal{#1}{C11}{176}{%
  \ifstrequal{#1}{C12}{210}{%
  \ifstrequal{#1}{C2}{5}{%
  \ifstrequal{#1}{C3}{12}{%
  \ifstrequal{#1}{C4}{22}{%
  \ifstrequal{#1}{C5}{35}{%
  \ifstrequal{#1}{C6}{51}{%
  \ifstrequal{#1}{C7}{70}{%
  \ifstrequal{#1}{C8}{92}{%
  \ifstrequal{#1}{C9}{117}{%
  \ifstrequal{#1}{L2}{4}{%
  \ifstrequal{#1}{L3}{1728}{%
  \ifstrequal{#1}{L4}{597{,}196{,}800}{%
  \ifstrequal{#1}{L5}{303{,}395{,}084{,}697{,}600{,}000}{%
  \ifstrequal{#1}{P10}{232{,}792{,}560}{%
  \ifstrequal{#1}{P11}{232{,}792{,}560}{%
  \ifstrequal{#1}{P12}{5{,}354{,}228{,}880}{%
  \ifstrequal{#1}{P2}{6}{%
  \ifstrequal{#1}{P3}{60}{%
  \ifstrequal{#1}{P4}{420}{%
  \ifstrequal{#1}{P5}{2520}{%
  \ifstrequal{#1}{P6}{27{,}720}{%
  \ifstrequal{#1}{P7}{360{,}360}{%
  \ifstrequal{#1}{P8}{360{,}360}{%
  \ifstrequal{#1}{P9}{12{,}252{,}240}{%
  \ifstrequal{#1}{R2}{12}{%
  \ifstrequal{#1}{R3}{17{,}280}{%
  \ifstrequal{#1}{R4}{10{,}450{,}944{,}000}{%
  \ifstrequal{#1}{R5}{6{,}371{,}296{,}778{,}649{,}600{,}000}{%
  \ifstrequal{#1}{U2}{2}{%
  \ifstrequal{#1}{U3}{288}{%
  \ifstrequal{#1}{U4}{24{,}883{,}200}{%
  \ifstrequal{#1}{U5}{2{,}528{,}292{,}372{,}480{,}000}{%
  \ifstrequal{#1}{all_lean}{13 of 13}{%
  \ifstrequal{#1}{band3_0}{\{12,11,10\}}{%
  \ifstrequal{#1}{band3_1}{\{9,8,7,6\}}{%
  \ifstrequal{#1}{band3_2}{\{5,4,3,2,1\}}{%
  \ifstrequal{#1}{barnes_arg_5}{10}{%
  \ifstrequal{#1}{below_total}{302{,}382}{%
  \ifstrequal{#1}{below_total_3}{83{,}598}{%
  \ifstrequal{#1}{below_total_4}{108{,}504}{%
  \ifstrequal{#1}{below_total_5}{79{,}320}{%
  \ifstrequal{#1}{below_total_6}{30{,}960}{%
  \ifstrequal{#1}{inc_k_max}{12}{%
  \ifstrequal{#1}{k2_canon_5}{12}{%
  \ifstrequal{#1}{k2_cyc_2}{0}{%
  \ifstrequal{#1}{k2_cyc_3}{0}{%
  \ifstrequal{#1}{k2_cyc_4}{0}{%
  \ifstrequal{#1}{k2_cyc_5}{24}{%
  \ifstrequal{#1}{k2_cyc_6}{0}{%
  \ifstrequal{#1}{k2_cyc_7}{832}{%
  \ifstrequal{#1}{k2_per_7}{8}{%
  \ifstrequal{#1}{k2_total_2}{2}{%
  \ifstrequal{#1}{k2_total_3}{12}{%
  \ifstrequal{#1}{k2_total_4}{72}{%
  \ifstrequal{#1}{k2_total_5}{480}{%
  \ifstrequal{#1}{k2_total_6}{3600}{%
  \ifstrequal{#1}{k2_total_7}{30{,}240}{%
  \ifstrequal{#1}{k_big_table_max}{5}{%
  \ifstrequal{#1}{k_first_return_max}{7}{%
  \ifstrequal{#1}{k_plateau2_hi}{11}{%
  \ifstrequal{#1}{k_plateau2_lo}{10}{%
  \ifstrequal{#1}{k_table_max}{12}{%
  \ifstrequal{#1}{labeled_states_k3}{103{,}680}{%
  \ifstrequal{#1}{lcm_hi_7}{13}{%
  \ifstrequal{#1}{lean_claims}{13}{%
  \ifstrequal{#1}{lean_decls}{291}{%
  \ifstrequal{#1}{lean_footguns}{11}{%
  \ifstrequal{#1}{lean_main}{8}{%
  \ifstrequal{#1}{lean_negative}{35}{%
  \ifstrequal{#1}{lean_nonvacuous}{11}{%
  \ifstrequal{#1}{lean_positive}{35}{%
  \ifstrequal{#1}{lean_secondary}{5}{%
  \ifstrequal{#1}{lean_source_files}{14}{%
  \ifstrequal{#1}{main_lean}{8 of 8}{%
  \ifstrequal{#1}{n_census_max}{7}{%
  \ifstrequal{#1}{n_k3_below}{11}{%
  \ifstrequal{#1}{phi_k_lo}{2}{%
  \ifstrequal{#1}{phi_k_max}{40}{%
  \ifstrequal{#1}{s3_state}{((12,9,5),\allowbreak (8,4,11,7,3),\allowbreak (2,10,6,1))}{%
  \ifstrequal{#1}{states_k3_n11}{1{,}796{,}256{,}000}{%
  \ifstrequal{#1}{two_k_7}{14}{%
  \ifstrequal{#1}{two_k_8_minus_1}{15}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{C10}{one hundred forty-five}{%
  \ifstrequal{#1}{C11}{one hundred seventy-six}{%
  \ifstrequal{#1}{C12}{two hundred ten}{%
  \ifstrequal{#1}{C2}{five}{%
  \ifstrequal{#1}{C3}{twelve}{%
  \ifstrequal{#1}{C4}{twenty-two}{%
  \ifstrequal{#1}{C5}{thirty-five}{%
  \ifstrequal{#1}{C6}{fifty-one}{%
  \ifstrequal{#1}{C7}{seventy}{%
  \ifstrequal{#1}{C8}{ninety-two}{%
  \ifstrequal{#1}{C9}{one hundred seventeen}{%
  \ifstrequal{#1}{L2}{four}{%
  \ifstrequal{#1}{L3}{one thousand seven hundred twenty-eight}{%
  \ifstrequal{#1}{P2}{six}{%
  \ifstrequal{#1}{P3}{sixty}{%
  \ifstrequal{#1}{P4}{four hundred twenty}{%
  \ifstrequal{#1}{P5}{two thousand five hundred twenty}{%
  \ifstrequal{#1}{P6}{twenty-seven thousand seven hundred twenty}{%
  \ifstrequal{#1}{P7}{three hundred sixty thousand three hundred sixty}{%
  \ifstrequal{#1}{P8}{three hundred sixty thousand three hundred sixty}{%
  \ifstrequal{#1}{R2}{twelve}{%
  \ifstrequal{#1}{R3}{seventeen thousand two hundred eighty}{%
  \ifstrequal{#1}{U2}{two}{%
  \ifstrequal{#1}{U3}{two hundred eighty-eight}{%
  \ifstrequal{#1}{barnes_arg_5}{ten}{%
  \ifstrequal{#1}{below_total}{three hundred two thousand three hundred eighty-two}{%
  \ifstrequal{#1}{below_total_3}{eighty-three thousand five hundred ninety-eight}{%
  \ifstrequal{#1}{below_total_4}{one hundred eight thousand five hundred four}{%
  \ifstrequal{#1}{below_total_5}{seventy-nine thousand three hundred twenty}{%
  \ifstrequal{#1}{below_total_6}{thirty thousand nine hundred sixty}{%
  \ifstrequal{#1}{inc_k_max}{twelve}{%
  \ifstrequal{#1}{k2_canon_5}{twelve}{%
  \ifstrequal{#1}{k2_cyc_2}{zero}{%
  \ifstrequal{#1}{k2_cyc_3}{zero}{%
  \ifstrequal{#1}{k2_cyc_4}{zero}{%
  \ifstrequal{#1}{k2_cyc_5}{twenty-four}{%
  \ifstrequal{#1}{k2_cyc_6}{zero}{%
  \ifstrequal{#1}{k2_cyc_7}{eight hundred thirty-two}{%
  \ifstrequal{#1}{k2_per_7}{eight}{%
  \ifstrequal{#1}{k2_total_2}{two}{%
  \ifstrequal{#1}{k2_total_3}{twelve}{%
  \ifstrequal{#1}{k2_total_4}{seventy-two}{%
  \ifstrequal{#1}{k2_total_5}{four hundred eighty}{%
  \ifstrequal{#1}{k2_total_6}{three thousand six hundred}{%
  \ifstrequal{#1}{k2_total_7}{thirty thousand two hundred forty}{%
  \ifstrequal{#1}{k_big_table_max}{five}{%
  \ifstrequal{#1}{k_first_return_max}{seven}{%
  \ifstrequal{#1}{k_plateau2_hi}{eleven}{%
  \ifstrequal{#1}{k_plateau2_lo}{ten}{%
  \ifstrequal{#1}{k_table_max}{twelve}{%
  \ifstrequal{#1}{labeled_states_k3}{one hundred three thousand six hundred eighty}{%
  \ifstrequal{#1}{lcm_hi_7}{thirteen}{%
  \ifstrequal{#1}{lean_claims}{thirteen}{%
  \ifstrequal{#1}{lean_decls}{two hundred ninety-one}{%
  \ifstrequal{#1}{lean_footguns}{eleven}{%
  \ifstrequal{#1}{lean_main}{eight}{%
  \ifstrequal{#1}{lean_negative}{thirty-five}{%
  \ifstrequal{#1}{lean_nonvacuous}{eleven}{%
  \ifstrequal{#1}{lean_positive}{thirty-five}{%
  \ifstrequal{#1}{lean_secondary}{five}{%
  \ifstrequal{#1}{lean_source_files}{fourteen}{%
  \ifstrequal{#1}{n_census_max}{seven}{%
  \ifstrequal{#1}{n_k3_below}{eleven}{%
  \ifstrequal{#1}{phi_k_lo}{two}{%
  \ifstrequal{#1}{phi_k_max}{forty}{%
  \ifstrequal{#1}{two_k_7}{fourteen}{%
  \ifstrequal{#1}{two_k_8_minus_1}{fifteen}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{all_lean}{13 of 13}{%
  \ifstrequal{#1}{main_lean}{8 of 8}{%
  \textbf{[MISSING RATIO: #1]}}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{census_k2}{%
$2$ & $2$ & $0$ & --- \\
$3$ & $12$ & $0$ & --- \\
$4$ & $72$ & $0$ & --- \\
$5$ & $480$ & $24$ & $6$ \\
$6$ & $3{,}600$ & $0$ & --- \\
$7$ & $30{,}240$ & $832$ & $8$ \\
  }{%
  \ifstrequal{#1}{hand_k2}{%
$0$ & $(5, 3)$ & $(2, 4, 1)$ & $5, 2$ & $0$ \\
$1$ & $(3, 5, 2)$ & $(4, 1)$ & $3, 4$ & $1$ \\
$2$ & $(5, 2)$ & $(1, 4, 3)$ & $5, 1$ & $0$ \\
$3$ & $(2, 5, 1)$ & $(4, 3)$ & $2, 4$ & $1$ \\
$4$ & $(5, 1)$ & $(3, 4, 2)$ & $5, 3$ & $0$ \\
$5$ & $(1, 5, 3)$ & $(4, 2)$ & $1, 4$ & $1$ \\
$6$ & $(5, 3)$ & $(2, 4, 1)$ & \multicolumn{2}{l}{returned to $t=0$} \\
  }{%
  \ifstrequal{#1}{values_big}{%
$2$ & $5$ & $6$ & $12$ & $2$ & $4$ \\
$3$ & $12$ & $60$ & $17{,}280$ & $288$ & $1{,}728$ \\
$4$ & $22$ & $420$ & $10{,}450{,}944{,}000$ & $24{,}883{,}200$ & $597{,}196{,}800$ \\
$5$ & $35$ & $2{,}520$ & $6{,}371{,}296{,}778{,}649{,}600{,}000$ & $2{,}528{,}292{,}372{,}480{,}000$ & $303{,}395{,}084{,}697{,}600{,}000$ \\
  }{%
  \ifstrequal{#1}{values_period}{%
$2$ & $5$ & $6$ & --- \\
$3$ & $12$ & $60$ & $10$ \\
$4$ & $22$ & $420$ & $7$ \\
$5$ & $35$ & $2{,}520$ & $6$ \\
$6$ & $51$ & $27{,}720$ & $11$ \\
$7$ & $70$ & $360{,}360$ & $13$ \\
$8$ & $92$ & $360{,}360$ & $1$ \\
$9$ & $117$ & $12{,}252{,}240$ & $34$ \\
$10$ & $145$ & $232{,}792{,}560$ & $19$ \\
$11$ & $176$ & $232{,}792{,}560$ & $1$ \\
$12$ & $210$ & $5{,}354{,}228{,}880$ & $23$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}}%
}

\title[Pentagonal minimum deck size and exact period...]{Pentagonal minimum deck size and exact period for $k$-player War cycles}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $8$ of $8$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/k-player-war-smallest-cycle-and-period}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-03-000100, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
In deterministic $k$-player War with distinct ranks $\{1,\dots,n\}$, each turn every non-empty pile plays its top card, and the highest card's seat collects them under its pile in decreasing order. For every $k \ge 2$, a cycle keeping all $k$ players active needs $n \ge C(k) = k(3k-1)/2$, a pentagonal number; Spivey settled $k = 2$, and Rolando independently $k = 3$ ($n = 12$, or $n = 20$ for round-robin deals). The bound is sharp: every state of an explicit rotating family $R_k$ lies on an all-active cycle at $n = C(k)$, at every turn its piles hold between $k$ and $2k-1$ cards, and its minimal labeled period is $P(k) = \operatorname{lcm}(1,\dots,2k-1)$. Conversely, at $n = C(k)$ every state on an all-active cycle lies in $R_k$ up to seat permutation, giving exactly $U(k) = k!\,(k+1)!\cdots(2k-1)!/P(k)$ unlabeled cycles and $k!\,U(k)$ labeled cycles, all of period $P(k)$. All 8 of 8 main results and 5 secondary results are proved in pure-core Lean~4 under standard axioms. Companion result page: \url{https://mathdiscoveries.org/results/k-player-war-smallest-cycle-and-period}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Spivey's $2$-player game of War needs at least $5$ cards to cycle when ranks are distinct and the winning card goes back first~\cite{Spivey2010}; for $3$ players, concurrent work by Rolando~\cite{Rolando2026} independently establishes the unrestricted minimum $\val{C3}$ and the round-robin minimum $20$ (following Davis's $23$-card round-robin example~\cite{Davis2026}). With $k\ge 3$ players, an empty seat can never rejoin the game, so a cycle can outlast one or more of the players who started it. We ask how many cards a cycle needs if every player keeps a pile for general $k \ge 2$.

A state of $\operatorname{War}_k(n)$ distributes the distinct ranks $1,\dots,n$ among $k$ labeled queues. At each turn $T$, every nonempty queue shows its front card. The seat showing the highest card takes the trick, appending the shown cards to its queue in decreasing order. A state with at most one nonempty pile is fixed. Call a state \emph{all-active} when every seat has cards, and call a periodic orbit an \emph{all-active cycle} when every state along it is all-active. Write $C(k)$ for the least $n$ admitting such a state $s$ with $T^p(s)=s$ for some $p\ge1$. At this minimum, the family $R_k$ of ordered piles in Section~\ref{sec:defs} contains exactly one representative of each all-active cycling state up to seat permutation.

\begin{highlightbox}
\begin{theorem}[Pentagonal Lower Bound]\label{thm:pentagonal-lower}
  For every integer $k \ge 2$ and every integer $n \ge 1$, if $\operatorname{War}_k(n)$ admits an all-active cycle, then
  \[
    n \ge \frac{k(3k-1)}{2}.
  \]
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Rotating Family Achievability]\label{thm:rotating-cycle}
  For every integer $k \ge 2$ and $n = k(3k-1)/2$, every state $s \in R_k$ is an all-active state of $\operatorname{War}_k(n)$ lying on an all-active cycle ($T^p(s) = s$ for some $p \ge 1$).
\end{theorem}
\end{highlightbox}

\begin{proposition}[Uniform Pile-Length Invariant]\label{prop:rotating-lengths}
  For every integer $k \ge 2$ and every $s \in R_k$, at every turn $t \ge 0$ every pile $q$ of $T^t(s)$ has length satisfying $k \le |q| < 2k$.
\end{proposition}

\begin{corollary}[Exact Minimum Deck Size]\label{cor:minimum-deck}
  For every integer $k \ge 2$, the minimum deck size admitting an all-active cycle of $\operatorname{War}_k(n)$ is the pentagonal number
  \[
    C(k) = \frac{k(3k-1)}{2}.
  \]
\end{corollary}

\begin{highlightbox}
\begin{theorem}[Exact Minimal Labeled Period on $R_k$]\label{thm:rotating-period}
  For every integer $k \ge 2$ and every $s \in R_k$, the minimal labeled period $\min\{p \ge 1 : T^p(s) = s\}$ is exactly
  \[
    P(k) = \operatorname{lcm}(1,2,\dots,2k-1).
  \]
\end{theorem}
\end{highlightbox}

\begin{proposition}[Upper-Half LCM Identity]\label{prop:lcm-identity}
  For every integer $k \ge 2$,
  \[
    \operatorname{lcm}(1,2,\dots,2k-1) = \operatorname{lcm}(k,k+1,\dots,2k-1).
  \]
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Complete Threshold Classification]\label{thm:threshold-classification}
  For every integer $k \ge 2$ and $n = k(3k-1)/2$, every state $s$ lying on an all-active cycle of $\operatorname{War}_k(n)$ belongs to $R_k$ after permuting the seat labels.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Uniform Threshold Period]\label{cor:threshold-period}
  For every integer $k \ge 2$ and $n = k(3k-1)/2$, every all-active cycle of $\operatorname{War}_k(n)$ has minimal labeled period exactly $P(k) = \operatorname{lcm}(1,2,\dots,2k-1)$.
\end{corollary}

\begin{highlightbox}
\begin{theorem}[Exact Threshold Cycle Counts]\label{thm:threshold-counts}
  For every integer $k \ge 2$ and $n = k(3k-1)/2$, the period $\operatorname{lcm}(1,2,\dots,2k-1)$ divides $\prod_{j=0}^{k-1}(k+j)!$, and the exact number of all-active cycles of $\operatorname{War}_k(n)$ is
  \[
    U(k) = \frac{1}{\operatorname{lcm}(1,2,\dots,2k-1)}\prod_{j=0}^{k-1}(k+j)!
  \]
  modulo seat permutations in $S_k$, and
  \[
    L(k) = k!\,U(k) = \frac{k!}{\operatorname{lcm}(1,2,\dots,2k-1)}\prod_{j=0}^{k-1}(k+j)!
  \]
  with labeled seats.
  In particular, at $k=2$, $n=\val{C2}$ there are $U(2)=\val{U2}$ unlabeled and $L(2)=\val{L2}$ labeled cycles, all of period $\val{P2}$; at $k=3$, $n=\val{C3}$ there are $U(3)=\val{U3}$ unlabeled and $L(3)=\val{L3}$ labeled cycles, all of period $\val{P3}$.
\end{theorem}
\end{highlightbox}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/discovery_architecture.png}
  \caption{Discovery and proof architecture for $k$-player deterministic War: (i) main and secondary mathematical results, (ii) discovery and verification stages, and (iii) how each result is proved. All \valratio{main_lean} main results and all \valratio{all_lean} proved results are pure-core Lean~4 kernel proofs; the unsettled boundary above $C(k)$ is shown at the bottom.}
  \label{fig:architecture}
\end{figure}

The minimum admits gaps above it. For $k=2$ a cycle exists at $n=5,7$, while no deal cycles at $n=6$ (Okwor, Theorem~4.1~\cite{Okwor2026}). The order within the trick matters as well. Returning the cards in increasing order gives the smaller minimum $k(k+1)/2$ (Section~\ref{sec:census}).

Box~1 constructs a rotating state for each of $k=2,3,4$ and checks every turn through its first labeled return. The ranks are assigned in bands, largest first, to the slots defined in Section~\ref{sec:defs}.
\begin{figure}[htbp]

\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (replayed in compute.py)\ }},
  labelposition=topline
]
import math
def box_step(s):
    act = [i for i, p in enumerate(s) if p]
    if len(act) < 2:
        return s
    sh = [s[i][0] for i in act]
    w = act[sh.index(max(sh))]
    tr = tuple(sorted(sh, reverse=True))
    return tuple(p[1:] + (tr if i == w else ())
                 for i, p in enumerate(s))
def box_rotating(k):
    seats = [range(k)] + [[*range(i, k), *range(k)]
                          for i in range(1, k)]
    top, bands = k * (3 * k - 1) // 2, []
    for j in range(k):
        bands.append(iter(range(top, top - k - j, -1)))
        top -= k + j
    return tuple(tuple(next(bands[j]) for j in seat)
                 for seat in seats)
for k in (2, 3, 4):
    s, p = box_rotating(k), math.lcm(*range(1, 2 * k))
    c = s
    for t in range(1, p + 1):
        c = box_step(c)
        assert (c == s) == (t == p)
\end{Verbatim}
\vspace{2pt}

\end{figure}

\subsection{Proof Roadmap}
First, a card that always wins when shown gives a lower bound on the length of each pile. Second, equality determines the winning seats turn by turn. To recover the order of the remaining cards, we use periodicity to compare ranks first within a turn and then across turns. This last comparison explains why the same family gives both the construction and the classification (Figure~\ref{fig:architecture}).

\section{Definitions, Notation, and Setup}\label{sec:defs}
\subsection{Game states and transition map}
Number the seats $0,\dots,k-1$ and read each pile $P_i$ from front to back. The concatenation of the piles is a permutation of $1,\dots,n$, so the winning card is unique. On a played turn $T$ each active pile shows and removes its front card. The largest shown card wins, and its seat appends the trick in decreasing order. Write $T^t$ for $t$ turns of this rule, with $T^0$ the identity. Since an empty pile stays empty, all iterates of an all-active returning state are all-active. Its minimal labeled period is the least positive return time with the seat labels held fixed.

\subsection{The rotating family}
A \emph{place} is a position in a trick, indexed from $0$ at the winning card through $k-1$ at the smallest card. Write $D=(0,\dots,k-1)$ for a whole trick in place order. In the layout for $R_k$, seat $0$ holds $D$, and seat $i>0$ holds the suffix $(i,\dots,k-1)$ followed by $D$. Thus the lengths are $k,2k-1,2k-2,\dots,k+1$, totaling $k(3k-1)/2$. Place $j$ occurs in all $k$ whole tricks and in the first $j$ nonempty suffixes, for a total of $k+j$ slots.

To form $R_k$, give place $0$ the largest $k$ ranks, place $1$ the next $k+1$, and so on. A card from any band outranks every card of the next. Permuting the ranks independently within the slots of each band gives all $|R_k|=\prod_{j=0}^{k-1}(k+j)!$ states of this family.

\subsection{Counting cycles}
Write $\Theta_k$ for the states on all-active cycles at $n=C(k)$. States in $\Theta_k$ belong to the same labeled cycle if one is a time shift of the other. If a seat permutation is also allowed, their cycles agree up to seat permutation. We count the respective classes by $L(k)$ and $U(k)$.

Table~\ref{tab:hand-k2} gives a full orbit. The ranks $5$ and $4$ occupy place $0$ and each stays in its own pile, although their pile lengths alternate. For $k=3$, the state $\val{s3_state}$ has winners $0,2,1$ on its first $3$ turns and first returns at turn $\val{P3}$ (independently exhibited in Remark~6 of Rolando~\cite{Rolando2026}).
\begin{table}[t]\papertablefit{1}
  \centering
  \caption{Complete period-$6$ trace of the rotating state $((5,3),\allowbreak(2,4,1)) \in R_2$ in $\operatorname{War}_2(5)$.}
  \label{tab:hand-k2}
  \small
  \begin{tabular}{@{}clllc@{}}
    \toprule
    Turn $t$ & Seat $0$ & Seat $1$ & Shown & Winner \\
    \midrule
\valtable{hand_k2}
    \bottomrule
  \end{tabular}
\end{table}

\section{Proof of the Main Results}\label{sec:proofs}

\subsection{A protected card in each pile}\label{sec:proof-lower}
Extend an all-active orbit of period $p$ to all integer times by periodicity. Write $s_i(t)=|P_i(t)|$. Each seat plays one card per turn, so every card in its pile at time $t-n$ has reached the front before $t$. What remains at time $t$ is a suffix of the concatenated tricks won since $t-n$. It consists of a possibly empty proper suffix of one trick followed by whole tricks. The initial suffix has length $s_i(t)\bmod k$.

The maximum rank in a pile cannot increase. Losing removes a card, and winning adds only opponents' cards smaller than the winner. Periodicity therefore keeps the maximum constant. Since the ranks are distinct, its unique card $m_i$ stays in seat $i$ and wins whenever shown. This extends Spivey's Lemma~2~\cite{Spivey2010}. Consider the last time before $t$ that seat $i$ showed $m_i$. Such a turn exists by the preceding queue argument. The seat took back a whole trick headed by $m_i$, and its $k-1$ followers are still behind it because none can reach the front first.

At depth $d_i(t)$, counting from zero, $m_i$ will next appear at turn $t+d_i(t)$ regardless of intervening wins. Protected cards in different piles cannot be shown together since both must win. Their depths are therefore distinct nonnegative integers, and the followers give
\begin{equation}\label{eq:pile-depth-bound}
    s_i(t)\ge d_i(t)+k.
\end{equation}
The least sum of $k$ distinct nonnegative depths is $0+\cdots+(k-1)$. Summing the pile bounds gives $n\ge k^2+k(k-1)/2=k(3k-1)/2$, proving Theorem~\ref{thm:pentagonal-lower}. The trick decomposition also yields the bound by averaging. The intact trick lies after the initial suffix, so $s_i(t)\ge k+(s_i(t)\bmod k)$. Each length drops by one modulo $k$ every turn. The residues in each pile average $(k-1)/2$ over $k$ turns, while the sum of lengths stays $n$.

\subsection{The rotating construction and its period}\label{sec:proof-rotating}
Give each card of $s\in R_k$ its initial place as a permanent label. At turn $t$ the row in seat $i$ has the prescribed layout for index $h=(i+t)\bmod k$. At $t=0$ this is the definition. Assuming the layout, the front places run once through $0,\dots,k-1$. The bands put the shown cards in place order, so the seat with $h=0$ wins and appends $D$ behind the remaining suffix $(1,\dots,k-1)$. Each other seat removes the first place of its suffix. When $h=k-1$ this leaves just $D$. All seats now have the row for $(h+1)\bmod k$, proving the assertion by induction. The lengths stay between $k$ and $2k-1$ inclusive (Proposition~\ref{prop:rotating-lengths}).
\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/block_permutation.png}
  \caption{Cycle decomposition of the $k$-turn block slot permutation $\Phi$ on a rotating state for $k=3$, $n=\val{C3}$ (top, period $\val{P3}$) and $k=4$, $n=\val{C4}$ (bottom, period $\val{P4}$). Each circle represents one slot labeled by its seat index; arrows follow the card in that slot to its slot $k$ turns later. Place $j$ decomposes into $\gcd(k,j)$ cycles of length $(k+j)/\gcd(k,j)$.}
  \label{fig:block-map}
\end{figure}

\paragraph{Following a card through a block.}
Pile lengths decrease by one modulo $k$, so any labeled return takes a multiple of $k$ turns. After $k$ turns all seats recover their layouts. The moves depend only on the places, so following each card through the block defines a fixed slot permutation $\Phi$. For place $j$ write $m_i$ for the number of its slots in seat $i$. Each seat has one, with an extra slot precisely when $1\le i\le j$. Number these slots $r=0,\dots,m_i-1$ from front to back.

In one block, seat $i$ shows place $j$ exactly once, at $t=(j-i)\bmod k$. It plays the original head of its place-$j$ queue, since any arrival joins behind that head. The card goes to the winning seat $w=(-t)\bmod k=(i-j)\bmod k$. Each seat wins once and receives exactly one card of this place. Hence $\Phi(i,0)=(w,m_w-1)$ and $\Phi(i,r)=(i,r-1)$ for $r>0$. This also covers $j=0$, when the head returns to the same seat.

Write $g=\gcd(k,j)$, including $g=k$ for $j=0$. Translation by $-j$ cycles through each residue class of seats modulo $g$. Along one such circuit $\Phi$ visits every slot of each seat from back to front, then jumps to the next seat's tail (Figure~\ref{fig:block-map}). The class contains $k/g$ seats and $j/g$ of the indices $1,\dots,j$. Its circuit length is therefore $(k+j)/g$.

Since all cards are distinct, the state returns after $km$ turns exactly when every circuit length divides $m$. The condition $(k+j)/\gcd(k,j)\mid m$ is equivalent to $k+j\mid km$ by cancellation of the greatest common divisor. Thus the first return is the least common multiple of $k,\dots,2k-1$. For each $1\le d<k$, the multiple $d\lceil k/d\rceil$ lies between $k$ and $k+d-1$, so adjoining $1,\dots,k-1$ does not change the least common multiple. This proves Theorem~\ref{thm:rotating-period} and Proposition~\ref{prop:lcm-identity}. Every rotating state returns while all seats remain active (Theorem~\ref{thm:rotating-cycle}). Filling each band in descending order supplies such a state, attaining the lower bound and proving Corollary~\ref{cor:minimum-deck}.

The proof in \texttt{Rotating.lean} follows the card shown from place $j$. It repeats after $k+j$ turns and takes distinct values in any $k+j$ consecutive turns. The formalized return criterion is divisibility of the turn number by every $k+j$. The slot decomposition above gives a separate written proof, checked by simulation through $k=\val{phi_k_max}$.
\subsection{Equality determines the bands and the counts}\label{sec:proof-threshold}
Suppose now that $n=k(3k-1)/2$ on an all-active orbit of period $p$. Equality in the depth sum and in~\eqref{eq:pile-depth-bound} holds at every turn. The depths are $0,\dots,k-1$, and seat $i$ has exactly $d_i(t)+k$ cards. Its final $k$ cards are the intact trick headed by $m_i$. The preceding $d_i(t)<k$ cards form a suffix of the previous trick. The seat of depth zero wins, sending its depth to $k-1$, while each other depth falls by one. Relabel once at $t=0$ by $d_i(0)=(-i)\bmod k$. Then $d_i(t)=(-i-t)\bmod k$ and seat $(-t)\bmod k$ wins at turn $t$.

\paragraph{From local order to rank bands.}
Label each card by its offset in the trick that brought it to its current pile. Its label can in principle change when the card is next collected. The suffix of length $d_i(t)$ followed by the whole trick makes the front label $(i+t)\bmod k$, so each turn shows one card of every place. Write $x_j(t)$ for the rank shown from place $j$ and $y_j(t)$ for the rank returned to place $j$. The latter ranks are sorted, largest first. The winner began with $k$ cards. After playing, it puts $y_j(t)$ behind $k-1+j$ cards, so the next appearance of that card gives
\begin{equation}\label{eq:shift-recurrence}
    x_j(t+k+j)=y_j(t).
\end{equation}
Summing over one period gives $\sum_t x_j(t)=\sum_t y_j(t)$ for each $j$, since the shift permutes the times modulo $p$. For $1\le m\le k$, the first $m$ returned ranks are the largest $m$ shown, hence $\sum_{j<m}(y_j(t)-x_j(t))\ge0$. Its sum over time is zero by the preceding identity. Each prefix difference must vanish at each turn. Subtracting consecutive prefixes yields $y_j(t)=x_j(t)$ everywhere. In particular $x_j$ repeats after $k+j$ turns, and $x_j(t)>x_{j+1}(t)$ at each turn for $j<k-1$.

At time zero, place $j$ in a whole trick sits at depth $d_i(0)+j$, giving depths $j,\dots,k+j-1$ once each. A suffix of length $d$ also holds place $j$ if $d\ge k-j$, at depth $d-(k-j)$. These extra depths run from $0$ to $j-1$. Thus the $k+j$ initial cards of place $j$ appear once each on the first $k+j$ turns, and each recurs in its own time class modulo $k+j$. Pick any card of place $j$ and any of place $j+1$. Their moduli $k+j$ and $k+j+1$ are coprime, so the Chinese remainder theorem puts both on show at a common turn. The pointwise rank inequality orders this particular pair. Every adjacent pair of bands is consequently separated, establishing membership in $R_k$ after the chosen seat relabeling (Theorem~\ref{thm:threshold-classification}). Play commutes with seat relabeling, so the period proved for $R_k$ holds throughout $\Theta_k$ (Corollary~\ref{cor:threshold-period}).

\paragraph{Counting with and without seat labels.}
The seat group acts on $\Theta_k$. Each state there has a unique representative in $R_k$ because its distinct lengths determine the permutation into the prescribed order. Conversely all $k!$ relabelings of each representative lie in $\Theta_k$, giving $|\Theta_k|=k!\,|R_k|$.

To pass from states to cycles, suppose $T^r(y)=\sigma(y)$ for $y\in\Theta_k$, a seat permutation $\sigma$, and $0\le r<P(k)$. The global maximum never changes seats, so $\sigma$ fixes its seat. That pile recovers its length, forcing $k\mid r$ by the length residues. Every pile now recovers its length, since $k,\dots,2k-1$ have different residues modulo $k$. Their distinctness forces $\sigma$ to be the identity, and minimality of the period gives $r=0$. Thus the $k!$ relabelings of a labeled cycle are disjoint cycles, each of $P(k)$ states. Division gives $U(k)=|R_k|/P(k)$ and $L(k)=k!\,U(k)$, including the asserted divisibility. Substitution of $k=2,3$ gives the values in Theorem~\ref{thm:threshold-counts}.

The pure-core formalization enumerates the independent band assignments without duplicates, then lists their seat permutations. Its counting lemma divides the length of a duplicate-free list meeting every class by the common number of members of each class \emph{in that list}.

\subsection{Survival and elimination}\label{sec:pigeonhole}
\begin{proposition}[Pigeonhole Pile-Size Bound]\label{prop:pigeonhole-sizes}
  For every integer $k \ge 2$ and every state $s \in \operatorname{War}_k(n)$ such that $T^{k-1}(s)$ is all-active (without assuming periodicity), for every integer $j \ge 1$ fewer than $j$ piles of $s$ have length strictly less than $j$ (equivalently, the sorted pile lengths $s_{(1)} \le \dots \le s_{(k)}$ satisfy $s_{(j)} \ge j$ for all $1 \le j \le k$).
\end{proposition}

\begin{corollary}[Triangular Survival Bound]\label{cor:pigeonhole-deck}
  For every integer $k \ge 2$ and every state $s \in \operatorname{War}_k(n)$ such that $T^{k-1}(s)$ is all-active,
  \[
    n \ge \frac{k(k+1)}{2}.
  \]
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:pigeonhole-sizes} and Corollary~\ref{cor:pigeonhole-deck}]
  Survival through turn $k-1$ implies survival at every earlier turn. If $j$ piles initially held fewer than $j$ cards, then $j\le k$ and each would have to win during the first $j-1$ turns to stay in play. There are only $j-1$ winners counted with multiplicity. This proves the pile bound, and summing the ordered lengths $s_{(j)}\ge j$ gives $n\ge k(k+1)/2$.
\end{proof}

\begin{proposition}[Necessity of the All-Active Condition for $k \ge 3$]\label{prop:without-all-active}
  If the all-active condition is dropped, then for every integer $k \ge 3$, $\operatorname{War}_k(5)$ has a state $s$ with exactly $k - 2$ empty seats such that exactly $2$ cards are shown at every turn $t \ge 0$ (so exactly $2$ seats are active at every turn), $T^6(s) = s$, and $T^p(s) \neq s$ for $0 < p < 6$; in particular $s$ lies on a cycle of minimal labeled period $6$ (place the $2$-player cycle $((5,3),(2,4,1))$ in $2$ seats).
\end{proposition}

\begin{proposition}[Concrete $3$-Player Elimination into a $2$-Active $6$-Cycle]\label{prop:three-player-example}
  In $\operatorname{War}_3(5)$, the all-active initial state $((1),\allowbreak(2,3,4),\allowbreak(5))$ eliminates seat $0$ on turn $1$, reaching $((),\allowbreak(3,4),\allowbreak(5,2,1))$, and enters $((),\allowbreak(4,2),\allowbreak(1,5,3))$ after $3$ turns; the latter lies on a $2$-active cycle of minimal labeled period $6$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:without-all-active} and~\ref{prop:three-player-example}]
  Padding Table~\ref{tab:hand-k2} with empty seats leaves every move unchanged. Exactly $2$ cards are shown per turn and the first return is at turn $6$. In the $3$-player example the first trick is $(5,2,1)$, leaving seat $0$ empty. The next winners show $5$ and $4$. The nonempty piles are successively $((3,4),(5,2,1))$, $((4),(2,1,5,3))$, and $((4,2),(1,5,3))$. The last pair lies in $R_2$ since its place-zero cards are $4,5$. Theorem~\ref{thm:rotating-period} gives its least period $\val{P2}$.
\end{proof}

\section{Computational Verification and Empirical Picture}\label{sec:comp}

Tables~\ref{tab:values} and~\ref{tab:periods} give the exact counts and periods. The period increases from $P(k-1)$ to $P(k)$ precisely when $2k-2$ or $2k-1$ is a prime power. For example, $\val{two_k_7}=2\cdot7$ and $\val{two_k_8_minus_1}=3\cdot5$ already divide $P(7)$, giving $P(8)=P(7)=\val{P7}$. All computations use exact integers.
\begin{table}[htbp]\papertablefit{2}
  \centering
  \caption{Exact minimum deck size $C(k)$, minimal labeled period $P(k)$, rotating family size $|R_k|$, unlabeled threshold cycle count $U(k)$, and labeled threshold cycle count $L(k)$ for $k = 2, 3, 4, 5$.}
  \label{tab:values}
  \small
  \begin{tabular}{@{}rrrrrr@{}}
    \toprule
    $k$ & $C(k)$ & $P(k)$ & $|R_k|$ & $U(k)$ & $L(k)$ \\
    \midrule
\valtable{values_big}
    \bottomrule
  \end{tabular}
\par\medskip

\begin{minipage}[t]{0.485\linewidth}
  \centering
  \caption{Minimum deck size $C(k)$, period $P(k) = \operatorname{lcm}(1,\dots,2k-1)$, and growth factor $P(k)/P(k-1)$ for $k = 2,\dots,\val{k_table_max}$.}
  \label{tab:periods}
  \small
  \begin{tabular}{@{}rrrr@{}}
    \toprule
    $k$ & $C(k)$ & $P(k)$ & $P(k)/P(k-1)$ \\
    \midrule
\valtable{values_period}
    \bottomrule
  \end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.485\linewidth}
  \centering
  \caption{Exhaustive $2$-player census of $\operatorname{War}_2(n)$ for $n = 2,\dots,7$.}
  \label{tab:k2-census}
  \small
  \begin{tabular}{@{}rrrc@{}}
    \toprule
    $n$ & All-active states & Cycle states & Period \\
    \midrule
\valtable{census_k2}
    \bottomrule
  \end{tabular}
\end{minipage}
\end{table}

\subsection{Exhaustive State Searches and Non-Monotonicity}\label{sec:census}
\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/k2_census.png}
  \caption{Exhaustive census of all-active states and cycle states in $2$-player deterministic War for $n = 2,\dots,7$: (a) cycle-state counts and periods, showing that no all-active cycles exist below $C(2) = \val{C2}$ or at $n = 6$; at $n = 5$ all $\val{k2_cyc_5}$ cycle states have period $\val{P2}$, and at $n = 7$ all $\val{k2_cyc_7}$ cycle states have period $\val{k2_per_7}$; (b) comparison against the total all-active state space on a logarithmic scale.}
  \label{fig:k2-census}
\end{figure}

Each ordering of the deck, cut at $k-1$ distinct internal gaps, gives one labeled all-active state. Following successors until elimination or a repeated state enumerates its cyclic part. Figure~\ref{fig:k2-census} and Table~\ref{tab:k2-census} show the gap at $n=6$ between the $2$-player cycles at $n=5,7$. At $n=7$ the period is $\val{k2_per_7}$, already different from $P(2)$. Across $3\le k\le6$ and $k\le n\le\val{n_census_max}$, none of the $\val{below_total}$ states cycles with every seat active.

For the canonical rotating deal, direct play gives first return $P(k)$ and lengths in $[k,2k-1]$ for $2\le k\le\val{k_first_return_max}$. For $k=3$, advancing one turn and restoring the prescribed seat order partitions the $\val{R3}$ representatives in $R_3$ into $\val{U3}$ orbits of length $\val{P3}$. The replay also tests that no nonidentity relabeling of an orbit representative occurs on its labeled cycle. These orbits count cycles modulo seat permutation. The group $S_3$ permutes the $\val{labeled_states_k3}$ states of $\Theta_3$ and acts freely on their labeled cycles. The prescribed order of lengths selects just one representative of each state orbit for $R_3$.

\paragraph{Increasing putback.}
Returning the trick in increasing order gives minimum $k(k+1)/2$ for every $k\ge2$. The survival argument in Section~\ref{sec:pigeonhole} uses only the number of winners and gives the same triangular lower bound. For equality take consecutive rank bands $B_0<\cdots<B_{k-1}$ of sizes $1,\dots,k$. Give seat $i$ one card from each of $B_i,\dots,B_{k-1}$ in that order. Each band $B_j$ supplies exactly $j+1$ cards. Among the $k$ distinct suffix types the singleton shows the highest band and wins. Increasing putback restores a full row to that seat, and each other suffix loses its first band. Hence the finite family with one pile of each type stays all-active and contains a cycle.

This is a written proof for the reversed rule. Computation returns the chosen deals to themselves for $2\le k\le\val{inc_k_max}$. In particular $((1,2),(3))$ has period $2$ and $((1,2,4),(3,5),(6))$ has period $6$. For $2$ players the loser-first rule is discussed in Spivey's Section~4~\cite{Spivey2010} and Okwor's Section~8~\cite{Okwor2026}. The Lean library treats decreasing putback.

An independent archived C enumeration found no $3$-player all-active cycles for $3\le n\le\val{n_k3_below}$. At $n=\val{C3}$ its search over trick-structured states found $\val{labeled_states_k3}$ cycle states, each rotating after seat relabeling and each of period $\val{P3}$. These archived searches are distinct from the Python replay. The formal verification summary records the Lean coverage for the \val{lean_claims} numbered results.
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{KPlayer\penalty5000{}War\penalty5000{}Smallest\penalty5000{}Cycle\penalty5000{}And\penalty5000{}Period} ($291$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $13$ of $13$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-03-000100. Statement audit: 13/13 exact (automated check only). Witness module (Sanity.lean via KPlayerWarSmallestCycleAndPeriod/receipt.json): 11 of 11 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($19$ definitions, $13$ theorem signatures), $11$ of $11$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/k-player-war-smallest-cycle-and-period}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}03-\allowbreak{}000100}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:pentagonal-lower}: Pentagonal Lower Bound & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}pentagonal\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:rotating-cycle}: Rotating Family Achievability & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}rotating\_\allowbreak{}on\_\allowbreak{}all\_\allowbreak{}active\_\allowbreak{}cycle} \\
Proposition~\ref{prop:rotating-lengths}: Uniform Pile-Length Invariant & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}rotating\_\allowbreak{}pile\_\allowbreak{}lengths} \\
Corollary~\ref{cor:minimum-deck}: Exact Minimum Deck Size & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}minimum\_\allowbreak{}deck\_\allowbreak{}size} \\
Theorem~\ref{thm:rotating-period}: Exact Minimal Labeled Period on $R_k$ & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}rotating\_\allowbreak{}minimal\_\allowbreak{}period} \\
Proposition~\ref{prop:lcm-identity}: Upper-Half LCM Identity & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}lcm\_\allowbreak{}up\allowbreak{}To\_\allowbreak{}eq\_\allowbreak{}lcm\_\allowbreak{}upper\_\allowbreak{}half} \\
Theorem~\ref{thm:threshold-classification}: Complete Threshold Classification & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}threshold\_\allowbreak{}cycle\_\allowbreak{}is\_\allowbreak{}rotating} \\
Corollary~\ref{cor:threshold-period}: Uniform Threshold Period & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}threshold\_\allowbreak{}cycle\_\allowbreak{}minimal\_\allowbreak{}period} \\
Theorem~\ref{thm:threshold-counts}: Exact Threshold Cycle Counts & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}threshold\_\allowbreak{}cycle\_\allowbreak{}count} \\
Proposition~\ref{prop:pigeonhole-sizes}: Pigeonhole Pile-Size Bound & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}pigeonhole\_\allowbreak{}sorted\_\allowbreak{}sizes} \\
Corollary~\ref{cor:pigeonhole-deck}: Triangular Survival Bound & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}pigeonhole\_\allowbreak{}deck\_\allowbreak{}size} \\
Proposition~\ref{prop:without-all-active}: Necessity of the All-Active Condition for $k \ge 3$ & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}five\_\allowbreak{}card\_\allowbreak{}cycle\_\allowbreak{}without\_\allowbreak{}all\_\allowbreak{}active} \\
Proposition~\ref{prop:three-player-example}: Concrete $3$-Player Elimination into a $2$-Active $6$-Cycle & Lean Kernel & \texttt{KPlayer\allowbreak{}War\allowbreak{}Smallest\allowbreak{}Cycle\allowbreak{}And\allowbreak{}Period.\allowbreak{}three\_\allowbreak{}player\_\allowbreak{}five\_\allowbreak{}card\_\allowbreak{}example} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}\label{sec:prior}

\subsection{Earlier models of War}
Spivey's Lemma~2 identifies the protected card for $2$ players, and his Theorem~3 proves $C(2)=5$~\cite{Spivey2010}. Section~4 remarks, without proof, that multiplayer cycling distributions of this type exist, notes their inaccessibility from a standard deal unless $k$ is a power of $2$, and poses Open Questions~5 and~6. Here the minimum ranges over all deals.

For $3$ players under the same decreasing-rank pickup rule, Davis~\cite{Davis2026} (an unrefereed online note) constructed a $23$-card round-robin deal that enters an all-active cycle of period $90$, addressing Spivey's Question~5. Concurrently with our work, Rolando~\cite{Rolando2026} independently proved that $n=\val{C3}$ is the smallest unrestricted deck admitting an all-active $3$-player cycle (Corollary~2, matching the $k=3$ case of Theorem~\ref{thm:pentagonal-lower} and Corollary~\ref{cor:minimum-deck}) and exhibited the same $\val{C3}$-card period-$\val{P3}$ state as Section~\ref{sec:defs} (Remark~6). Rolando's Theorem~1 further establishes that $n=20$ is the exact minimum deck size for a round-robin deal at $k=3$, using a $20$-card period-$180$ witness, a self-contained descent proof for $n \in \{16, 17\}$, and three independent symbolic searches ruling out $n=19$.

Okwor's Theorem~5.1 treats $2$ players with an odd deck~\cite{Okwor2026}. When player one is about to win, the respective pile sizes are $2a$ and $2b+1$, where $a,b\ge1$ and $a+b=(n-1)/2$. The length is exactly $\operatorname{lcm}(n+1,2a,2b)$. At $5$ cards this gives period $6$, and Theorem~5.2 counts $2$ cycles up to seat permutation by linear extensions; jointly with Spivey's Theorems~3 and~6, these results recover the $k=2$ instances of Theorems~\ref{thm:rotating-period}, \ref{thm:threshold-classification}, and~\ref{thm:threshold-counts} and Corollary~\ref{cor:threshold-period}. Theorem~4.1 excludes a cycle at $6$ cards by enumeration. Section~10, Problem~5 recalls Spivey's multiplayer reachability observation.

Random return order gives finite expected duration in the $2$-player model of Lakshtanov and Roshchina~\cite{LakshtanovRoshchina2012}. Adjei, Krishnan, and Mossel relate randomized multiplayer War to sticky random walks on a simplex~\cite{AdjeiKrishnanMossel2026}. Khovanova and Pathak study win-loss posets for terminating single-use games~\cite{KhovanovaPathak2025}. Bhatia, Chin, Mani, and Mossel obtain expected duration of order $n^2$ for several randomized $2$-player variants, including one with Bradley--Terry winners~\cite{BhatiaEtAl2026}. Weed allows choices of return order and battles on ties. His Theorem~1 gives PSPACE-hardness for forcing a win, and Corollary~1 gives PSPACE-completeness for bounded survival~\cite{Weed2015}. His question about forcing a cycle concerns strategic play.

\subsection{Sequence comparisons and search coverage}
OEIS A000326 and A076100 list the pentagonal numbers and the upper-half least common multiples. A296607 lists $G(2k)=\prod_{i=0}^{2k-2}i!$. Its agreement with $U(k)$ stops after $k=4$. Indeed, canceling factorials gives $Q_k=U(k)/G(2k)=(2k-1)!/(P(k)\prod_{i=0}^{k-1}i!)$, whence
\[
  \frac{Q_{k+1}}{Q_k}=\frac{2k(2k+1)}{k!}\frac{P(k)}{P(k+1)}.
\]
Here $P(k)\mid P(k+1)$. The first factor $f(k)$ is below one at $k=5$, and $f(k+1)/f(k)=(2k+3)/(k(2k+1))<1$ for $k\ge2$. Thus $Q_k$ strictly decreases for all $k\ge5$. Direct substitution gives $Q_2=Q_3=Q_4=1$ and $Q_5=1/2$, proving the claim for every $k\ge2$.

The search record covers Google Scholar, CORE, arXiv, OEIS, zbMATH, Zenodo, DataCite, HAL, MathOverflow, Mathematics Stack Exchange, and GitHub. Chappell's thesis abstract describes simulations of loop length by player count. The full texts of that thesis, Brever's follow-up, and the French expository articles of Delahaye and Mathieu (\emph{Pour la Science}, 1995 and 2025, cited by~\cite{Rolando2026}) were not read in full. Rate limits interrupted initial forward-citation searches for Spivey in OpenAlex and Semantic Scholar. Printed game-theory compendia and other non-English recreational periodicals remain unsearched.

\subsection{Open questions}
For $k\ge3$, it remains to characterize the deck sizes above $C(k)$ that support an all-active cycle and the minimal labeled periods that occur at each such size. A separate question, raised by Spivey in Section~4~\cite{Spivey2010}, asks which pairs $(k,n)$ allow a balanced (round-robin) initial deal to reach an all-active cycle; for $k=3$, this minimum is settled at $n=20$ by Rolando~\cite{Rolando2026} (Theorem~1, following Davis's $23$-card deal~\cite{Davis2026}), while the exact balanced-deal minimum remains open for $k \ge 4$.
\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The manuscript archive and companion Lean repository (linked from \url{https://mathdiscoveries.org/results/k-player-war-smallest-cycle-and-period}) supply the reproducibility materials. The exact-integer replay in \texttt{compute.py} verifies independent SHA-256 pins for $6$ files in \texttt{lean-\allowbreak{}inputs/}. It parses the witnesses and positive and negative tests directly from \texttt{Sanity.lean.txt}. Kernel verification belongs to the outer Lean build, which produced the axiom record for the compared declarations. The archive also contains the standalone figure scripts, their receipts, and the claim, fidelity, and reference ledgers.
\paragraph{Use of AI and referee status.}
AI systems discovered, proved, formalized in Lean~4, verified computationally, and drafted this manuscript.
No human mathematician has yet refereed the proof.

\end{document}